\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs}
\usepackage[left=25mm,right=25mm,top=24mm,bottom=25mm]{geometry}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Four small primes for Picard number one in Zheng's quartic K3 pencil},
 pdfauthor={a1gaoshanlaiyige},pdfsubject={Algebraic geometry and arithmetic of K3 surfaces}}
\newcommand{\QQ}{\mathbf Q}
\newcommand{\FF}{\mathbf F}
\newcommand{\ZZ}{\mathbf Z}
\newcommand{\PP}{\mathbf P}
\newcommand{\Pic}{\operatorname{Pic}}
\newcommand{\Br}{\operatorname{Br}}
\newcommand{\eps}{\varepsilon}
\newcommand{\HH}{H^2_{\text{\'et}}}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\title{\vspace{-10mm}Four small primes for Picard number one\\in Zheng's quartic K3 pencil}
\author{a1gaoshanlaiyige}
\date{December 2026}

\begin{document}
\maketitle
\begin{abstract}
We give an explicit sufficient condition for geometric Picard number one
in a quartic K3 pencil of Zheng. It compares discriminant square classes
at $5,7,11,13$ and certifies $2261$ of the $5005$ integer residue classes.
Among reduced fractions ordered by height the test succeeds with density
$221/576$. We tabulate the local polynomials, derive a point count including
the coordinate strata, and check 154 of the 280 traces by direct enumeration.
\end{abstract}

\section{A test for a given parameter}
Put $c=27/256$. For $t\in\QQ\setminus\{0,1\}$ consider the quartic
\begin{equation}\label{pencil}
 S_t:\qquad -x^4+x^3y+y^3z+z^3w=c^7t w^4\qquad\text{in }\PP^3.
\end{equation}
Zheng introduced this pencil in \cite[(1.1)]{zheng}. As explained
after Theorem A there, only finitely many rational parameters are
exceptional, but the proof does not determine them effectively.
For an individual fraction one can use the following test.

\begin{theorem}\label{main}
Reduce $t$ in $\PP^1(\FF_p)$ for each prime below. An entry $r:D$
assigns the signed square class $D$ to residue $r$. Ignore unlisted
residues, including infinity when $p$ divides the reduced denominator. If at least two \emph{different} classes
occur, then $\Pic(S_{t,\overline{\QQ}})=\ZZ h$, where $h$ is the hyperplane class.
\end{theorem}
\begin{center}
\renewcommand{\arraystretch}{1.16}
\begin{tabular}{rl}
\toprule
$p$ & Residue and square class\\
\midrule
$5$ & $2:{-1}$\\
$7$ & $2:{-7}\qquad 3:{-66}\qquad 4:{-2}$\\
$11$ & $6:{-1}\qquad 7:{-129}\qquad 8:{-65}$\\
$13$ & $3:{-187}\quad 5:{-329}\quad 8:{-13}\quad 9:{-3}\quad
10:{-3}\quad 11:{-26}\quad 12:{-102}$\\
\bottomrule
\end{tabular}
\end{center}
For instance, $t=3$ gives $-66$ and $-187$. For $t=4/7$ skip $7$ and
use $5$ and $13$, which give $-1$ and $-13$. At $t=182$, the two hits
at $5$ and $11$ both give $-1$. This last comparison is inconclusive.

We apply van Luijk's method \cite{vl} using the Artin--Tate formula
as in \cite{ej}. The rows for $5,7$ recover the earlier test
$t\equiv2,17,32\bmod 35$ for integral $t$. The four-prime calculation
comes from the Chinese notes \cite{notes}. This revision includes every
smooth residue, a height count and an extended direct check. The test
does not determine the full exceptional set.

\newpage
\section{How the local data give the theorem}
Fix $p\in\{5,7,11,13\}$ and $r\in\FF_p\setminus\{0,1\}$. Write $F$
for geometric Frobenius on the primitive part of
$\HH(S_{r,\overline{\FF}_p},\QQ_\ell(1))$, with $\ell\ne p$.

\paragraph{Determinant and good reduction.}
We recall Zheng's calculation \cite[Prop.~2.1]{zheng} to fix its
normalization at these primes. Let $R_j(u,\lambda)$ denote the
resultant of the partial derivatives of
$u x_1^4+\sum_{i<j} x_i^3 x_{i+1}+\lambda x_j^4$.
For $j\ge2$ and $u\ne0$, splitting off $x_1^2(4u x_1+3x_2)$ gives
\[
 R_j(u,\lambda)=R_{j-1}(0,\lambda)^2(4u)^{3^{j-1}}
                  R_{j-1}(-c/u^3,\lambda),\qquad
 R_1(u,\lambda)=4(u+\lambda).
\]
Here $R_j(0,\lambda)\ne0$ for $\lambda\ne0$ in characteristic greater
than three. Indeed, if the first nonzero coordinate of a common zero is
$x_i$ with $i<j$, its derivative forces $x_{i+1}=0$, and the next
derivative forces $x_i^3=0$. If $i=j$, use $4\lambda x_j^3$.
With $\lambda=-c^7 r$ the successive first coefficients are
$-1,c,-c^{-2},c^7$. Modulo squares their contribution, including
the terminal factor, is $(-1)c(-c^{-2})c^7(1-r)=c^6(1-r)$.
Thus the resultant is nonzero and has square class $1-r$. This also gives smoothness in characteristic zero when
$t\ne0,1$. In Saito's formula \cite[Thm.~3.5]{saito} the sign for a
quartic surface is positive and the divided discriminant removes the
square $4^{20}$. The twisted hyperplane class is fixed, so
$\det F=\eps=\bigl(\frac{1-r}{p}\bigr)$.

\paragraph{From traces to polynomials.}
The pairing is orthogonal in dimension 21. The eigenvalues other
than $\pm1$ occur in inverse pairs. The determinant therefore occurs
as an eigenvalue and removing it leaves a reciprocal factor $Q$ of
degree 20. Put
\[
 A_a=\#S_r(\FF_{p^a})-1-p^a-p^{2a},\qquad
 \det(1-zF)=(1-\eps z)Q(z),\qquad Q(z)=z^{20}Q(z^{-1}).
\]
By the trace formula the power sums of the reciprocal roots of $Q$
are $A_a/p^a-\eps^a$. Newton's identities through $a=10$ and
reciprocity now determine $Q$. Section~3 reports the calculation,
and Sections~4--5 give all the counting rules.

\paragraph{Discriminants and specialization.}
For every entry of Theorem~\ref{main}, $Q$ has no root of unity.
On the full twisted group the determinant polynomial is
$(1-z)(1-\eps z)Q(z)$. The two indicated eigenlines split off
separately, since the hyperplane line is nondegenerate and $\eps$ is
simple on its orthogonal complement. Over $\FF_{p^2}$ the fixed space
has dimension two and never grows further. The Tate theorem for K3
surfaces \cite[Cor.~2]{charles} gives geometric rank two, already
attained over $\FF_{p^2}$. With $D$ the signed determinant of the
N\'eron--Severi lattice over this field, Artin--Tate gives
\[
 p^2 Q(1)Q(-1)=-D\,\#\Br(S_{r,\FF_{p^2}})
 \qquad\text{\cite[(2.2)]{as}}.
\]
Indeed the remaining factors for $F^2$ multiply to $Q(1)Q(-1)$,
and $D<0$ by the index theorem. The finite Brauer group has square
order \cite{llr}. Thus the geometric lattice has class $-Q(1)Q(-1)$,
since a finite index changes its determinant by a square.

If the characteristic zero geometric rank were greater than one,
specialization preserving intersections \cite[Prop.~2.2]{vl} would give
a rank-two sublattice of finite index at both primes. The two square
classes would agree. Finally the K3 lattice is even, so $h^2=4$
precludes divisibility of $h$ by any integer greater than one.
This proves Theorem~\ref{main} subject to the finite calculations.

\newpage
\section{The local polynomials}
The coefficient column gives $[z^i]pQ$ for $0\le i\le10$, in increasing
order. In the last column a negative integer represents the square
class of $-Q(1)Q(-1)$. Otherwise the column gives all cyclotomic
factors of $Q$, with $\Phi_n$ denoting the $n$th cyclotomic polynomial.
Only rows with negative integers are used.

\begin{center}
\small
\renewcommand{\arraystretch}{1.09}
\setlength{\tabcolsep}{8pt}
\begin{tabular}{rrcll}
\toprule
$p$ & $r$ & $\eps$ & Coefficients of $pQ$ through degree ten & Class or factors\\
\midrule
$5$ & $2$ & $+$ & $5,5,5,7,6,2,1,2,2,4,3$ & $-1$ \\
$5$ & $3$ & $-$ & $5,0,5,-2,1,-4,-1,-1,-2,0,-2$ & $\Phi_{1}^2\Phi_{5}$ \\
$5$ & $4$ & $-$ & $5,-5,0,6,-8,0,3,-4,1,3,-2$ & $\Phi_{1}^2\Phi_{2}^2\Phi_{6}$ \\
\addlinespace[3pt]
$7$ & $2$ & $-$ & $7,0,0,-2,-1,0,-4,-1,1,0,2$ & $-7$ \\
$7$ & $3$ & $-$ & $7,0,7,-9,3,-10,4,-8,8,-4,12$ & $-66$ \\
$7$ & $4$ & $+$ & $7,7,7,12,10,7,6,-2,-4,-7,-14$ & $-2$ \\
$7$ & $5$ & $-$ & $7,-14,14,-16,17,-15,13,-13,11,-8,8$ & $\Phi_{1}^2$ \\
$7$ & $6$ & $+$ & $7,7,0,-2,-2,-1,-1,-2,-3,3,8$ & $\Phi_{2}^2$ \\
\addlinespace[3pt]
$11$ & $2$ & $-$ & $11,-22,12,-6,12,-1,-12,4,5,-5,4$ & $\Phi_{1}^2$ \\
$11$ & $3$ & $+$ & $11,11,13,7,7,6,4,7,5,10,6$ & $\Phi_{3}$ \\
$11$ & $4$ & $-$ & $11,0,-3,-12,-8,1,8,14,6,-11,-12$ & $\Phi_{1}^2\Phi_{3}$ \\
$11$ & $5$ & $-$ & $11,-11,17,-25,30,-35,30,-34,34,-28,30$ & $\Phi_{6}$ \\
$11$ & $6$ & $-$ & $11,0,5,4,4,4,8,3,4,1,10$ & $-1$ \\
$11$ & $7$ & $+$ & $11,22,25,19,19,25,30,28,26,34,38$ & $-129$ \\
$11$ & $8$ & $+$ & $11,11,9,3,-6,-6,-5,-6,2,14,11$ & $-65$ \\
$11$ & $9$ & $+$ & $11,22,43,57,73,89,103,120,128,132,133$ & $\Phi_{3}$ \\
$11$ & $10$ & $-$ & $11,-11,4,-2,-5,7,3,-4,-3,6,-12$ & $\Phi_{1}^2$ \\
\addlinespace[3pt]
$13$ & $2$ & $+$ & $13,26,13,-11,-20,-7,16,36,27,-11,-32$ & $\Phi_{2}^2$ \\
$13$ & $3$ & $-$ & $13,-26,26,-28,33,-37,28,-6,-4,4,-4$ & $-187$ \\
$13$ & $4$ & $+$ & $13,13,0,-3,-5,14,14,13,6,-5,8$ & $\Phi_{2}^4$ \\
$13$ & $5$ & $+$ & $13,13,26,15,14,9,6,13,16,26,27$ & $-329$ \\
$13$ & $6$ & $-$ & $13,-26,39,-30,14,-2,-1,-12,25,-44,48$ & $\Phi_{1}^2\Phi_{3}\Phi_{6}$ \\
$13$ & $7$ & $-$ & $13,0,13,-11,10,-22,8,-20,17,-17,18$ & $\Phi_{1}^2$ \\
$13$ & $8$ & $-$ & $13,-26,26,-24,21,-22,19,-1,-10,15,-20$ & $-13$ \\
$13$ & $9$ & $-$ & $13,0,0,9,4,-3,8,2,0,4,-2$ & $-3$ \\
$13$ & $10$ & $+$ & $13,13,0,-4,-16,-18,-11,-16,6,27,24$ & $-3$ \\
$13$ & $11$ & $+$ & $13,13,13,23,21,16,24,22,24,26,26$ & $-26$ \\
$13$ & $12$ & $-$ & $13,0,0,-15,13,-4,5,-17,17,-13,10$ & $-102$ \\
\bottomrule
\end{tabular}
\end{center}

\noindent
To reproduce the coefficients without rational polynomial arithmetic,
start with $C_0=1$ and use
\[
 C_i=-\frac1i\sum_{j=1}^i\big(A_j-(\eps p)^j\big) C_{i-j},
 \qquad [z^i]pQ(z)=p^{1-i}C_i.
\]
We test each of the 28 rows for divisibility by monic $\Phi_n$
using integer arithmetic. No order above 800 is needed, since
$\varphi(n)^2\ge n/2$ by multiplication over prime powers and
$\varphi(n)\le20$. In fact the largest candidate is 66. On the row
$(7,3)$ one finds $-Q(1)Q(-1)=-1056/49$ and on $(13,3)$ one finds
$-748/169$. Their classes are $-66$ and $-187$, respectively.

The \href{https://a1gaoshanlaiyige.github.io/math-research-notes/k3/}{companion files}
give all 280 traces, the exact rational special values on the selected
rows, and the programs to regenerate both tables.

\newpage
\section{A count including the coordinate strata}
Fix $q=p^a$, $M=q-1$ and the Teichm\"uller character $\omega$ on
$\FF_q^\times$. For $0\le s<M$ define
\[
 \gamma=(27,-36,12,-4,1),\qquad r_j=[\gamma_j s]_M,\qquad
 u_{jk}=\left\{\frac{p^k r_j}{M}\right\}
 \quad(1\le j\le5,\ 0\le k<a),
\]
where brackets give the least nonnegative residue and braces the
fractional part. Set
\[
 v(s)=\sum_{j,k}u_{jk},\quad G_s=\prod_{j,k}\Gamma_p(u_{jk}),\quad
 b_s=\begin{cases}q& M\mid12s\text{ or }M\mid9s,\\1&\text{otherwise}.\end{cases}
\]
Here $\Gamma_p$ is Morita's gamma function. For $s\ne0$ and each $k$ the sum over
$j$ is a positive integer, since $\sum_j\gamma_j=0$ and $r_5=s$.
Thus $v(s)\ge a$ for $s\ne0$.

\begin{proposition}\label{counter}
For $S_r$ in~\eqref{pencil} the primitive trace satisfies
\begin{equation}\label{trace}
 M A_a=-q-\sum_{s=1}^{M-1} b_s(-1)^{v(s)}p^{v(s)-a}
                       G_s\,\omega(c^7r)^s .
\end{equation}
\end{proposition}
\begin{proof}
Partition projective points by the nonempty set $I$ of nonzero
coordinates. List the monomials as $x^4,x^3y,y^3z,z^3w,w^4$, with
coefficients $-1,1,1,1,-c^7r$, and let $J(I)$ index those active on
this stratum. Detect the equation with an additive character
$\psi$ induced by the trace to $\FF_p$. The zero additive parameter
contributes $M^{|I|-1}/q$. For nonzero parameter expand each term using
\[
 \psi(u)=M^{-1}\sum_{j=0}^{M-1}g(\omega^{-j})\,\omega^j(u),\qquad
 g(\chi)=\sum_{x\in\FF_q^\times}\chi(x)\psi(x).
\]
Summing over the parameter and the coordinates and dividing by $M$
for projective scaling gives the multiplier $M^{|I|-|J|}/q$.
Pad the inactive indices with zeros. The exponent matrix times the
index vector and the sum of its coordinates must vanish modulo $M$.
Starting at $r_5=s$, the equations for $w,z,y$ give in turn
$-4s,12s,-36s$, and the sum gives $r_1=27s$. These also satisfy the
equation for $x$. The coefficient signs contribute $\omega(-1)^{28s}=1$.

By Gross--Koblitz \cite{gk,mc}, with the compatible choice of
$\pi^{p-1}=-p$, the product of the active Gauss sums is
$(-1)^{|J|}(-p)^{v(s)}G_s$. Here $g(1)=-1$ and $\Gamma_p(0)=1$.
After multiplication by $M$, the sum of the stratum weights for
$J_s=\{j:r_j\ne0\}$ is
\[
 W_s=\sum_{I:J(I)\supseteq J_s}(-1)^{|J(I)|}M^{1+|I|-|J(I)|}.
\]
If $s$ has additive order $d>1$, index $j$ vanishes exactly if
$d\mid\gamma_j$. For $d\nmid108$ all indices are nonzero and $W_s=-1$.
For $d\mid108$, summing over the fifteen nonempty masks gives $-q$
for $d=2,3,4,6,9,12$ and $-1$ otherwise. For the zero index,
$W_0+\sum_I M^{|I|}=q[M(1+q+q^2)-q]$. These polynomial identities
are checked in the companion code by evaluation at six integers, as
all degrees are at most five. The zero terms contribute
$[W_0+\sum_I M^{|I|}]/q$ to $M\#S_r(\FF_q)$, so subtracting
$M(1+q+q^2)$ yields~\eqref{trace}.
\end{proof}

\newpage
\section{Two ways to reproduce the traces}
\subsection*{Exact recovery from a short residue}
By the Weil bound $|A_a|\le21q$. Take $N=p^e$ with $e=a+3$ for
$p=5,7$ and $e=a+2$ for $p=11,13$. In either case $N>42q$.
Since $M$ is a unit, the centered representative obtained from
\eqref{trace} modulo $N$ recovers $A_a$ exactly. Lift the nonzero
residue of $c^7r$ to its Teichm\"uller representative by raising any
integer lift to $p^{e-1}$ modulo $N$.

Put $B=p^{\lceil e/2\rceil}$. For $0\le j<B$ and $b\ge0$ use
\begin{equation}\label{block}
 \Gamma_p(j+bB)\equiv\Gamma_p(j)
 \left[1+b\left(\Gamma_p(B)-1+
 B\sum_{\substack{0<i<j\\p\nmid i}}i^{-1}\right)\right]\pmod N.
\end{equation}
Indeed $\Gamma_p(n)=(-1)^n\prod_{0<i<n,\ p\nmid i}i$ for positive
integers. A complete block of length $p^m$ has signed unit product
one modulo $p^m$, by inverse pairing. This gives periodicity modulo
$p^m$ and extends the evaluation to $p$-adic inputs by continuity.
In a block shifted by a multiple of $B$, the first-order correction to
the complete unit product vanishes since the sum of the inverses of all
units modulo $B$ is zero. Higher corrections vanish modulo $B^2$.
The complete blocks contribute $\Gamma_p(B)^b$ and the partial block
contributes the displayed sum. Since $B^2$ is divisible by $N$ and
$\Gamma_p(B)\equiv1\bmod B$, this proves~\eqref{block}.

The map $s\mapsto ps\bmod M$ permutes the factors and leaves the
prime-field character value unchanged. Each orbit contributes its
actual length times one term. Cyclic rotation of the $a$ base-$p$
digits gives $v(s)=\sum_j s_p(r_j)/(p-1)$ with $s_p$ digit sum.
After including the power of $p$ in $b_s$, terms of valuation at least
$e$ vanish. The rest need only the remaining precision. In the serial
program $N\le13^{12}$, $B\le13^6$ and $qB\le13^{16}<2^{64}$.
Products of two general residues modulo $N$ use unsigned 128-bit arithmetic.

\subsection*{An independent enumeration}
The program builds $\FF_q$ by trying monic relations of degree $a$
for $g$. It requires the powers of $g$ to visit each nonzero vector
of the quotient ring exactly once before returning to one. Thus every
nonzero element is invertible. In the chart $w=1$ the two summands at fixed $y$ are
$x^3(y-x)$ and $z^3+y^3z$. For $y=0$ count their values directly.
Otherwise write $y=g^{2m+j}$ for a generator $g$ and $j\in\{0,1\}$.
With $x=yu$ and $z=g^{3m}v$, their sum becomes
\[
 y^4u^3(1-u)+g^{9m}(v^3+g^{3j}v).
\]
Count the values of the three unscaled polynomials once. Scaling just
permutes the nonzero bins. For the two resulting histograms $L,R$,
the contribution is $\sum_{\xi\in\FF_q}L(\xi)R(c^7r-\xi)$.
Conjugate $y$ give equal counts. At infinity, $y=1$ gives one $z$
for each $x$ and $y=0$ gives one more point. Thus the affine count
minus $q^2$ is $A_a$.

For $q\le400000$ this reproduces 154 traces, through degrees $8,6,5,5$
at the four primes respectively. These computations use no gamma
values or input traces. The other 126 traces use~\eqref{trace} only.

\newpage
\section{Coverage and height}
There is a useful distinction between two hits and two different
classes. The only value shared between primes is $-1$, at
$(5,2)$ and $(11,6)$. Let $n_p$ be the number of allowed local
residues, including all the entries of Theorem~\ref{main}. Put
$k_p=1,3,3,7$ respectively and $m_p=n_p-k_p$. Among the
$\prod_p n_p$ tuples the number accepted is
\begin{equation}\label{census}
 \prod_p n_p-\prod_p m_p-\sum_p k_p\prod_{l\ne p}m_l-m_7m_{13}.
\end{equation}
Indeed the three subtractions remove zero hits, exactly one hit, and
two hits with the same class. The two entries of class $-3$ occur at the
same prime, so they cannot both occur in a tuple.
\begin{center}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{lrrrrr}
\toprule
Local set at $p$ & Total & None & One & Repeated & Accepted\\
\midrule
$\FF_p$ &5005&768&1952&24&2261\\
$\PP^1(\FF_p)$ &8064&1575&3360&35&3094\\
$\FF_p\setminus\{0,1\}$ &1485&96&408&8&973\\
\bottomrule
\end{tabular}
\end{center}
The first row counts integer classes modulo $L=5005$ by the Chinese
remainder theorem and gives a density of $323/715$. The last row
restricts to residues smooth in this model at every prime in the test.

\begin{proposition}
For $t=u/v$ in lowest terms with $v>0$, put $H(t)=\max(|u|,v)$.
The proportion accepted among parameters of height at most $X$ is
$221/576+O((\log X)/X)$ as $X\to\infty$.
\end{proposition}
\begin{proof}
Each prescribed projective tuple is represented by
$K=\prod_p(p-1)$ pairs modulo $L$. In $|u|\le X$, $1\le v\le X$,
impose primitivity by M\"obius inversion. A common divisor $d$
must be prime to $L$, and division by $d$ preserves the tuple.
Counting the resulting rectangle in each residue class gives
\[
 \sum_{\substack{d\le X\\(d,L)=1}}\mu(d)K
 \left(\frac{2X^2}{d^2 L^2}+O(X/d+1)\right)
 =\frac{2KX^2}{L^2}\prod_{\ell\ \mathrm{prime},\,\ell\nmid L}
     (1-\ell^{-2})+O(X\log X).
\]
The main term is positive and independent of the tuple. Omitting
$t=0,1$ affects at most two fractions. The second row gives
$3094/8064=221/576$.
\end{proof}
These counts measure the reach of this particular sufficient condition.
They do not estimate the frequency of geometric Picard number one.

\newpage
\section*{Reproduction and scope}
The companion package at
\href{https://a1gaoshanlaiyige.github.io/math-research-notes/k3/}{\texttt{math-research-notes/k3}}
includes the two counters and the tables. From the unpacked directory
run the following commands with Python 3.10 or later. The last two
commands also need a C++17 compiler with 128-bit unsigned integers.
\begin{verbatim}
  python3 Check.py 3 182 4/7
  python3 Check.py --direct
  python3 Check.py --recount
\end{verbatim}
The first command checks the stratum identities and reconstructs the
tables and the census from the saved traces. The second compares the
154 direct counts. The last recomputes all 280 traces from the
Gross--Koblitz formula, including the largest field of size $13^{10}$.
The defaults are serial. No external table of finite fields is required.

\paragraph{Provenance.}
The contributor participated in the research and verification of the
AI-assisted Chinese notes~\cite{notes}. OpenAI Codex (GPT-6) prepared
this English revision, including the height argument, the expanded
polynomial table, the direct counter and the Python checks. The finite
calculations assume the geometric inputs and the point-count formulas.
The arguments have not been formally verified or externally refereed.
No claim of priority is made.

\smallskip
{\footnotesize \copyright\ 2026 a1gaoshanlaiyige.
\href{https://creativecommons.org/licenses/by/4.0/}{CC BY 4.0}.}
\end{document}